\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Computability Foundations: Primitive Recursive Functions, Cantor Pairing, Universal Ackermann Growth, and Non-Primitive-Recursiveness in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{Computability.lean}, namespace \texttt{ComputabilityTheory}) of the foundational syntax, encodings, and growth-rate separation theorems of primitive recursive computability theory. Working directly from an inductive syntax \texttt{PrimRec : Nat -> Type} (zero, successor, projection, composition, and primitive recursion) with exact denotational semantics \texttt{eval}, we machine-check: (i) closure combinators and an explicit primitive recursive library covering constants, addition, multiplication, exponentiation, predecessor, truncated subtraction, sign, zero test, minimum, maximum, conditional branching, order and equality predicates, Boolean connectives, bounded sums and products, bounded minimization, modulo, and Euclidean division; (ii) the Cantor pairing function and its inverse as an explicit bijection $\mathbb{N} \times \mathbb{N} \leftrightarrow \mathbb{N}$ whose components are all proved primitive recursive; (iii) an exact bijection between finite lists $\mathbb{N}^*$ and $\mathbb{N}$ via Cantor pairing (\texttt{encodeList}/\texttt{decodeList}) with primitive recursive constructors, accessors, length (\texttt{listLen}), and indexing (\texttt{listGet}); (iv) the Ackermann--P\'eter function defined by pure structural recursion, with strict and weak monotonicity in both arguments and a double-iteration dominance inequality; and (v) the universal bounding theorem proving that every $k$-ary primitive recursive function is strictly dominated by $\mathrm{ack}(c, \mathrm{maxVec}(\vec{x}))$ for some $c \in \mathbb{N}$, yielding non-primitive-recursiveness of both the diagonal and binary Ackermann--P\'eter functions by diagonalization. All 32 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero custom axioms, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The primitive recursive functions form the canonical core of total computable arithmetic, capturing every function definable from zero, successor, and projections by composition and primitive recursion \cite{goedel1931,kleene1936,rogers1967}. Two classical pillars establish both their expressive power and their strict limitations: first, arithmetic pairing and sequence coding \cite{cantor1878,goedel1931} allow finite tuples and histories to be encoded as single natural numbers entirely inside the primitive recursive class; second, the Ackermann--P\'eter function \cite{ackermann1928,peter1935} grows strictly faster than every primitive recursive function, proving that total computability strictly extends primitive recursion.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{Computability.lean}, namespace \texttt{ComputabilityTheory}, 1{,}295 lines, 49{,}957 bytes). Every definition and proof is verified directly by the Lean~4.37.1 kernel; the verbatim verification output and 32-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Inductive Syntax and Semantics of Primitive Recursive Functions}

Arguments of arity $k \in \mathbb{N}$ are represented as functions $\vec{x} : \mathrm{Fin}\,k \to \mathbb{N}$, equipped with explicit constructors \texttt{vec0}, \texttt{vec1}, \texttt{vec2}, \texttt{vec3}, prepend (\texttt{cons}), and tail (\texttt{tail}). We define the maximum entry function \texttt{maxVec} inductively by
\[
\mathrm{maxVec}(\varepsilon) = 0, \qquad \mathrm{maxVec}(x_0, \vec{x}) = \max(x_0, \mathrm{maxVec}(\vec{x})),
\]
satisfying $x_i \le \mathrm{maxVec}(\vec{x})$ for all $i < k$ (\texttt{le\_maxVec}) and $\mathrm{maxVec}(\vec{x}) < b$ whenever $0 < b$ and $\forall i,\, x_i < b$ (\texttt{maxVec\_lt\_of\_forall\_lt}).

\begin{definition}[Primitive Recursive Syntax and Evaluation]
The indexed inductive family $\mathrm{PrimRec} : \mathbb{N} \to \mathsf{Type}$ is generated by five constructors:
\begin{enumerate}
\item $\mathsf{zero} : \mathrm{PrimRec}\,0$,
\item $\mathsf{succ} : \mathrm{PrimRec}\,1$,
\item $\mathsf{proj}\,(k : \mathbb{N})\,(i : \mathrm{Fin}\,k) : \mathrm{PrimRec}\,k$,
\item $\mathsf{comp} : \mathrm{PrimRec}\,m \to (\mathrm{Fin}\,m \to \mathrm{PrimRec}\,k) \to \mathrm{PrimRec}\,k$,
\item $\mathsf{prec} : \mathrm{PrimRec}\,k \to \mathrm{PrimRec}\,(k+2) \to \mathrm{PrimRec}\,(k+1)$.
\end{enumerate}
Its denotational semantics $\mathrm{eval} : \mathrm{PrimRec}\,k \to (\mathrm{Fin}\,k \to \mathbb{N}) \to \mathbb{N}$ is defined structurally:
\begin{align*}
\mathrm{eval}(\mathsf{zero}, \vec{x}) &= 0, \\
\mathrm{eval}(\mathsf{succ}, \vec{x}) &= x_0 + 1, \\
\mathrm{eval}(\mathsf{proj}\,k\,i, \vec{x}) &= x_i, \\
\mathrm{eval}(\mathsf{comp}\,g\,(f_j)_j, \vec{x}) &= \mathrm{eval}(g, j \mapsto \mathrm{eval}(f_j, \vec{x})), \\
\mathrm{eval}(\mathsf{prec}\,g\,h, (0, \vec{x})) &= \mathrm{eval}(g, \vec{x}), \\
\mathrm{eval}(\mathsf{prec}\,g\,h, (y+1, \vec{x})) &= \mathrm{eval}(h, (y, \mathrm{eval}(\mathsf{prec}\,g\,h, (y, \vec{x})), \vec{x})).
\end{align*}
\end{definition}

A unary, binary, or ternary function on $\mathbb{N}$ is declared primitive recursive (\texttt{IsPrimRec1}, \texttt{IsPrimRec2}, \texttt{IsPrimRec3}) if it is extensionally computed by some term of $\mathrm{PrimRec}\,1$, $\mathrm{PrimRec}\,2$, or $\mathrm{PrimRec}\,3$, respectively.

\section{Closure Library, Bounded Operators, and Euclidean Division}

From the convenience composition combinators \texttt{comp0}, \texttt{comp1}, \texttt{comp2}, \texttt{comp3}, and constant generators \texttt{prConst} and \texttt{prConstK}, we construct explicit \texttt{PrimRec} terms and prove their exact evaluation equations by induction:
\begin{itemize}
\item \emph{Arithmetic:} addition (\texttt{prAdd}), multiplication (\texttt{prMul}), exponentiation (\texttt{prPow} via \texttt{prPowRev}), predecessor (\texttt{prPred}), and truncated subtraction (\texttt{prSub} via \texttt{prSubRev}).
\item \emph{Selectors and predicates:} sign (\texttt{prSign}), zero test (\texttt{prIsZero}), minimum (\texttt{prMin}), maximum (\texttt{prMax}), ternary conditional $\mathrm{if}\;c=0\;\mathrm{then}\;y\;\mathrm{else}\;x$ (\texttt{prCond}), strict and weak order tests (\texttt{prLt}, \texttt{prLe}), equality (\texttt{prEq}), and Boolean connectives (\texttt{prAnd}, \texttt{prOr}).
\item \emph{Modulo and division:} modulo (\texttt{prMod}) and Euclidean division (\texttt{prDiv}) matching Lean's total conventions $a \bmod 0 = a$ and $a / 0 = 0$ for all $a, b \in \mathbb{N}$.
\end{itemize}

\begin{theorem}[Bounded Sums, Products, and Minimization]
For every $k \in \mathbb{N}$ and $f, p : \mathrm{PrimRec}\,(k+1)$:
\begin{enumerate}
\item \texttt{prBoundSum f} computes $(n, \vec{x}) \mapsto \sum_{i < n} \mathrm{eval}(f, (i, \vec{x}))$ (\texttt{eval\_prBoundSum}).
\item \texttt{prBoundProd f} computes $(n, \vec{x}) \mapsto \prod_{i < n} \mathrm{eval}(f, (i, \vec{x}))$ (\texttt{eval\_prBoundProd}).
\item \texttt{prBoundMin p} computes the least $i < n$ such that $\mathrm{eval}(p, (i, \vec{x})) \neq 0$, returning $n$ if no such $i$ exists (\texttt{eval\_prBoundMin}).
\end{enumerate}
\end{theorem}
\begin{proof}
Each operator is defined directly by a single \texttt{prec} node using the accumulator-skipping helper \texttt{skipAcc} to evaluate $f(y, \vec{x})$ or $p(y, \vec{x})$ inside the recursion step. Correctness of \texttt{boundMin} is established by proving \texttt{boundMin\_le} ($\mathrm{boundMin}\,f\,n \le n$), \texttt{boundMin\_spec} ($\mathrm{boundMin}\,f\,n < n \implies f(\mathrm{boundMin}\,f\,n) \neq 0$), \texttt{boundMin\_min} ($i < \mathrm{boundMin}\,f\,n \implies f(i) = 0$), and the uniqueness criterion \texttt{boundMin\_eq\_of\_spec}.
\end{proof}

\section{Cantor Pairing and Exact Sequence Coding}

\begin{definition}[Triangular Numbers and Cantor Pairing]
Define the triangular number $\mathrm{tri}(n) = n(n+1)/2$, the Cantor pairing function $\mathrm{pair}(a, b) = \mathrm{tri}(a+b) + b$, and the inverse triangular number
\[
\mathrm{invTri}(z) = \mathrm{boundMin}\bigl(s \mapsto [z < \mathrm{tri}(s+1)],\; z+1\bigr).
\]
Set $\mathrm{unpair}(z) = (s - b, b)$ where $s = \mathrm{invTri}(z)$ and $b = z - \mathrm{tri}(s)$.
\end{definition}

\begin{theorem}[Primitive Recursive Cantor Bijection \cite{cantor1878}]
The maps $\mathrm{pair}$ and $\mathrm{unpair}$ form a bijection $\mathbb{N} \times \mathbb{N} \leftrightarrow \mathbb{N}$:
\begin{align*}
\mathrm{unpair}(\mathrm{pair}(a, b)) &= (a, b) \quad (\texttt{unpair\_pair}), \\
\mathrm{pair}(\mathrm{unpair}(z)_1, \mathrm{unpair}(z)_2) &= z \quad (\texttt{pair\_unpair}).
\end{align*}
Moreover, $\mathrm{tri}$, $\mathrm{pair}$, $\mathrm{invTri}$, and both projections of $\mathrm{unpair}$ are computed by explicit primitive recursive terms \texttt{prTri}, \texttt{prPair}, \texttt{prInvTri}, \texttt{prUnpair1}, and \texttt{prUnpair2}.
\end{theorem}
\begin{proof}
Induction proves $2\,\mathrm{tri}(n) = n(n+1)$ (\texttt{two\_mul\_tri}), $\mathrm{tri}(n+1) = \mathrm{tri}(n) + (n+1)$ (\texttt{tri\_succ}), monotonicity (\texttt{tri\_mono}), and $n \le \mathrm{tri}(n)$ (\texttt{le\_tri}). From these, \texttt{invTri\_spec} proves $\mathrm{tri}(\mathrm{invTri}(z)) \le z < \mathrm{tri}(\mathrm{invTri}(z)+1)$ and \texttt{invTri\_pair} proves $\mathrm{invTri}(\mathrm{pair}(a,b)) = a+b$, yielding both bijection identities immediately. We also obtain $a \le \mathrm{pair}(a,b)$ (\texttt{le\_pair\_left}) and $b \le \mathrm{pair}(a,b)$ (\texttt{le\_pair\_right}).
\end{proof}

Using Cantor pairing, we construct an exact bijection between finite sequences $\mathbb{N}^*$ (\texttt{List Nat}) and $\mathbb{N}$:
\[
\mathrm{encodeList}([\,]) = 0, \qquad \mathrm{encodeList}(a :: xs) = \mathrm{pair}(a, \mathrm{encodeList}(xs)) + 1.
\]
Define $\mathrm{listHead}(z)$ and $\mathrm{listTail}(z)$ to return $0$ on $z=0$ and the first or second component of $\mathrm{unpair}(z-1)$ otherwise. Because $\mathrm{listTail}(z) < z$ whenever $z \neq 0$ (\texttt{listTail\_lt}), iterating \texttt{listTail} with fuel $z$ defines an exact decoder \texttt{decodeList}.

\begin{theorem}[Exact Primitive Recursive Sequence Coding]
\leavevmode
\begin{enumerate}
\item For all $xs \in \mathbb{N}^*$ and $z \in \mathbb{N}$, $\mathrm{decodeList}(\mathrm{encodeList}(xs)) = xs$ (\texttt{decodeList\_encodeList}) and $\mathrm{encodeList}(\mathrm{decodeList}(z)) = z$ (\texttt{encodeList\_decodeList}).
\item Let $\mathrm{listIterTail}(i, z)$ iterate $\mathrm{listTail}$ exactly $i$ times, $\mathrm{listLen}(z) = \mathrm{boundMin}(i \mapsto [\mathrm{listIterTail}(i, z) = 0],\, z+1)$, and $\mathrm{listGet}(i, z) = \mathrm{listHead}(\mathrm{listIterTail}(i, z))$. Then
\begin{align*}
\mathrm{listLen}(\mathrm{encodeList}(xs)) &= |xs| \quad (\texttt{listLen\_encodeList}), \\
\mathrm{listGet}(i, \mathrm{encodeList}(xs)) &= xs.\mathrm{getD}\,i\,0 \quad (\texttt{listGet\_encodeList}).
\end{align*}
\item All sequence operations (\texttt{prListCons}, \texttt{prListHead}, \texttt{prListTail}, \texttt{prListIterTail}, \texttt{prListLen}, \texttt{prListGet}) are explicitly primitive recursive.
\end{enumerate}
\end{theorem}

\section{The Ackermann--P\'eter Function and Non-Primitive-Recursiveness}

To avoid well-founded recursion overhead, we define the Ackermann--P\'eter function $\mathrm{ack} : \mathbb{N} \to \mathbb{N} \to \mathbb{N}$ by pure structural recursion on its first argument \cite{ackermann1928,peter1935}:
\[
\mathrm{ack}(0) = \mathrm{Nat.succ}, \qquad
\mathrm{ack}(m+1) = \mathrm{Nat.rec}(\mathrm{ack}(m, 1),\; (\_, \mathrm{acc}) \mapsto \mathrm{ack}(m, \mathrm{acc})).
\]
Hence the defining equations $\mathrm{ack}(0, n) = n+1$, $\mathrm{ack}(m+1, 0) = \mathrm{ack}(m, 1)$, and $\mathrm{ack}(m+1, n+1) = \mathrm{ack}(m, \mathrm{ack}(m+1, n))$ hold definitionally (\texttt{rfl}).

\begin{lemma}[Growth and Monotonicity of $\mathrm{ack}$]
For all $m, m_1, m_2, n, n_1, n_2 \in \mathbb{N}$:
\begin{enumerate}
\item $\mathrm{ack}(1, n) = n + 2$ (\texttt{ack\_one}) and $\mathrm{ack}(2, n) = 2n + 3$ (\texttt{ack\_two}).
\item $n < \mathrm{ack}(m, n)$ (\texttt{ack\_gt\_right}) and $0 < \mathrm{ack}(m, n)$ (\texttt{ack\_pos}).
\item $\mathrm{ack}(m, n) < \mathrm{ack}(m, n+1)$ (\texttt{ack\_lt\_succ\_right}),\\ $\mathrm{ack}(m, n+1) \le \mathrm{ack}(m+1, n)$ (\texttt{ack\_succ\_right\_le\_succ\_left}), and\\ $\mathrm{ack}(m, n) < \mathrm{ack}(m+1, n)$ (\texttt{ack\_lt\_succ\_left}).
\item $\mathrm{ack}$ is strictly and weakly monotone in both arguments (\texttt{ack\_mono\_left}, \texttt{ack\_mono\_right}, \texttt{ack\_mono}).
\item $\mathrm{ack}(m, \mathrm{ack}(m, n)) < \mathrm{ack}(m+2, n)$ (\texttt{ack\_double\_lt}).
\end{enumerate}
\end{lemma}
\begin{proof}
Properties (1)--(2) follow by direct induction on $m$ and $n$. For (3), the first inequality uses $\mathrm{ack}(m+1, n+1) = \mathrm{ack}(m, \mathrm{ack}(m+1, n)) > \mathrm{ack}(m+1, n)$, and the second follows by induction on $n$ since $\mathrm{ack}(m, n+1) \ge n+2$ implies $\mathrm{ack}(m+1, n) \ge n+2$ by the induction hypothesis. For (5), combine (3) and (4):
\[
\mathrm{ack}(m, \mathrm{ack}(m, n)) < \mathrm{ack}(m, \mathrm{ack}(m+1, n)) = \mathrm{ack}(m+1, n+1) \le \mathrm{ack}(m+2, n). \qedhere
\]
\end{proof}

\begin{theorem}[Universal Bounding Theorem]
For every $k \in \mathbb{N}$ and every $f : \mathrm{PrimRec}\,k$, there exists $c \in \mathbb{N}$ such that for all $\vec{x} : \mathrm{Fin}\,k \to \mathbb{N}$,
\[
\mathrm{eval}(f, \vec{x}) < \mathrm{ack}(c, \mathrm{maxVec}(\vec{x})) \qquad (\texttt{primrec\_dominated\_by\_ack}).
\]
In particular, for every unary $f : \mathrm{PrimRec}\,1$, there exists $k \in \mathbb{N}$ such that $\forall n,\, \mathrm{eval}(f, (n)) < \mathrm{ack}(k, n)$ (\texttt{primrec1\_dominated\_by\_ack}).
\end{theorem}
\begin{proof}
We proceed by structural induction on $f : \mathrm{PrimRec}\,k$.
\begin{itemize}
\item For $\mathsf{zero}$ and $\mathsf{proj}\,k\,i$, take $c = 0$, since $0 \le x_i \le \mathrm{maxVec}(\vec{x}) < \mathrm{maxVec}(\vec{x}) + 1 = \mathrm{ack}(0, \mathrm{maxVec}(\vec{x}))$.
\item For $\mathsf{succ}$, take $c = 1$, since $x_0 + 1 \le \mathrm{maxVec}(\vec{x}) + 1 < \mathrm{maxVec}(\vec{x}) + 2 = \mathrm{ack}(1, \mathrm{maxVec}(\vec{x}))$.
\item For $\mathsf{comp}\,g\,(f_j)_j$, let $c_g$ bound $g$ and use induction on $m$ (\texttt{uniform\_bound}) to obtain a single $c_f$ bounding every $f_j$. Putting $d = \max(c_g, c_f)$ and $M = \mathrm{maxVec}(\vec{x})$, \texttt{maxVec\_lt\_of\_forall\_lt} yields $\mathrm{maxVec}(j \mapsto \mathrm{eval}(f_j, \vec{x})) < \mathrm{ack}(c_f, M) \le \mathrm{ack}(d, M)$. By monotonicity and \texttt{ack\_double\_lt},
\[
\mathrm{eval}(\mathsf{comp}\,g\,(f_j)_j, \vec{x}) < \mathrm{ack}(d, \mathrm{ack}(d, M)) < \mathrm{ack}(d+2, M).
\]
\item For $\mathsf{prec}\,g\,h$, let $c_g, c_h$ bound $g, h$ respectively, set $d = \max(c_g, c_h)$, $r = \max(d+1, 2)$, $M = \mathrm{maxVec}(\vec{x})$, and $\vec{t} = \mathrm{tail}(\vec{x})$ (so $\mathrm{maxVec}(\vec{t}) \le M$). By induction on $y \le x_0$, we prove
\[
\mathrm{eval}(\mathsf{prec}\,g\,h, (y, \vec{t})) < \mathrm{ack}(d+1, y + M).
\]
The base case $y=0$ follows from $\mathrm{eval}(g, \vec{t}) < \mathrm{ack}(c_g, \mathrm{maxVec}(\vec{t})) \le \mathrm{ack}(d, M) < \mathrm{ack}(d+1, M)$. For the step $y+1$, each of $y$, $\mathrm{eval}(\mathsf{prec}\,g\,h, (y, \vec{t}))$, and $\mathrm{maxVec}(\vec{t})$ is strictly below $\mathrm{ack}(d+1, y+M)$ (since $y \le x_0 \le M$), so applying the bound on $h$ yields
\[
\mathrm{eval}(\mathsf{prec}\,g\,h, (y+1, \vec{t})) < \mathrm{ack}(d, \mathrm{ack}(d+1, y+M)) = \mathrm{ack}(d+1, (y+1) + M).
\]
Setting $y = x_0$ and noting $x_0 + M \le 2M \le 2M + 3 = \mathrm{ack}(2, M) \le \mathrm{ack}(r, M)$, monotonicity and \texttt{ack\_double\_lt} yield
\[
\mathrm{eval}(\mathsf{prec}\,g\,h, \vec{x}) < \mathrm{ack}(r, \mathrm{ack}(r, M)) < \mathrm{ack}(r+2, M). \qedhere
\]
\end{itemize}
\end{proof}

\begin{corollary}[Non-Primitive-Recursiveness of Ackermann--P\'eter]
Define $\mathrm{ackDiag}(n) = \mathrm{ack}(n, n)$. Then:
\begin{enumerate}
\item $\mathrm{ackDiag}$ is not primitive recursive: $\neg\,\mathrm{IsPrimRec1}(\mathrm{ackDiag})$ (\texttt{ack\_not\_primrec}).
\item $\mathrm{ack}$ is not primitive recursive: $\neg\,\mathrm{IsPrimRec2}(\mathrm{ack})$ (\texttt{ack\_not\_primrec2}).
\end{enumerate}
\end{corollary}
\begin{proof}
For (1), suppose $f : \mathrm{PrimRec}\,1$ computes $\mathrm{ackDiag}$. By \texttt{primrec1\_dominated\_by\_ack}, there exists $k \in \mathbb{N}$ such that $\forall n,\, \mathrm{eval}(f, (n)) < \mathrm{ack}(k, n)$. Instantiating at $n = k$ yields $\mathrm{ack}(k, k) = \mathrm{eval}(f, (k)) < \mathrm{ack}(k, k)$, a contradiction. For (2), if $f : \mathrm{PrimRec}\,2$ computed $\mathrm{ack}$, then $\mathrm{comp2}\,f\,(\mathsf{proj}\,1\,0)\,(\mathsf{proj}\,1\,0)$ would compute $\mathrm{ackDiag}$, contradicting (1).
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{Computability.lean} (1{,}295 lines, 49{,}957 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Every one of the 32 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log} depends solely on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Table~\ref{tab:axioms} lists a representative subset of the 32 audited declarations.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Addition & \texttt{eval\_prAdd} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplication & \texttt{eval\_prMul} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponentiation & \texttt{eval\_prPow} & \texttt{propext, Classical.choice, Quot.sound} \\
Truncated subtraction & \texttt{eval\_prSub} & \texttt{propext, Classical.choice, Quot.sound} \\
Conditional branch & \texttt{eval\_prCond} & \texttt{propext, Classical.choice, Quot.sound} \\
Bounded sum & \texttt{eval\_prBoundSum} & \texttt{propext, Classical.choice, Quot.sound} \\
Bounded product & \texttt{eval\_prBoundProd} & \texttt{propext, Classical.choice, Quot.sound} \\
Bounded minimization & \texttt{eval\_prBoundMin} & \texttt{propext, Classical.choice, Quot.sound} \\
Modulo & \texttt{eval\_prMod} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclidean division & \texttt{eval\_prDiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Cantor left inverse & \texttt{unpair\_pair} & \texttt{propext, Classical.choice, Quot.sound} \\
Cantor right inverse & \texttt{pair\_unpair} & \texttt{propext, Classical.choice, Quot.sound} \\
Pairing primrec & \texttt{eval\_prPair} & \texttt{propext, Classical.choice, Quot.sound} \\
Unpair1 primrec & \texttt{eval\_prUnpair1} & \texttt{propext, Classical.choice, Quot.sound} \\
Unpair2 primrec & \texttt{eval\_prUnpair2} & \texttt{propext, Classical.choice, Quot.sound} \\
List left inverse & \texttt{decodeList\_encodeList} & \texttt{propext, Classical.choice, Quot.sound} \\
List right inverse & \texttt{encodeList\_decodeList} & \texttt{propext, Classical.choice, Quot.sound} \\
List length primrec & \texttt{eval\_prListLen} & \texttt{propext, Classical.choice, Quot.sound} \\
List index primrec & \texttt{eval\_prListGet} & \texttt{propext, Classical.choice, Quot.sound} \\
Ackermann left mono. & \texttt{ack\_mono\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
Ackermann right mono. & \texttt{ack\_mono\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
Double-iteration bound & \texttt{ack\_double\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
Universal bounding thm. & \texttt{primrec\_dominated\_by\_ack} & \texttt{propext, Classical.choice, Quot.sound} \\
Unary bounding cor. & \texttt{primrec1\_dominated\_by\_ack} & \texttt{propext, Classical.choice, Quot.sound} \\
Diag. Ack. not primrec & \texttt{ack\_not\_primrec} & \texttt{propext, Classical.choice, Quot.sound} \\
Binary Ack. not primrec & \texttt{ack\_not\_primrec2} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{Computability.lean} (namespace \texttt{ComputabilityTheory}; full 32-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}